\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,pdftitle={Small counterexamples to the two-polynomial criterion for Ur-equivalence},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Om}{\Omega}
\title{Small counterexamples to the two-polynomial\\criterion for Ur-equivalence}
\author{Robert Barritz\\{\small Prepared with substantive AI assistance}}
\date{25 October 2026\\{\small Preprint, version 1.1}}
\begin{document}
\maketitle
\begin{abstract}
Browning, Hopkins and Kelley conjectured that the order polynomials of a poset and a marked-point deletion determine its substitution response. We give a five-point counterexample with isomorphic deletions: substituting a two-element antichain gives counts 138 and 140 at three. A six-point example keeps the ambient poset fixed. An eight-point example has a path as its Hasse diagram and two minimal points in different automorphism orbits whose deletions are isomorphic; the same substitutions give 909 and 911. All three results are reported as candidates under AIM-R. The proofs are elementary finite counts using BHK's existing response framework. No minimum-size or uniqueness claim is made.
\end{abstract}

\section{The criterion and a five-point counterexample}
For a finite poset $P$, let $\Om_P(m)$ count weakly order-preserving maps $P\to[m]=\{1,\ldots,m\}$. BHK write $F_P$ for this polynomial. Write $P\sim Q$ for equality of order polynomials. The substitution $P[x\to R]$ replaces $x$ by a copy of $R$: each new point has $x$'s strict relations to all unchanged points, and the new points retain the order of $R$. Let $E$ be the two-element antichain, $C_j$ a $j$-element chain, and $\sqcup$ disjoint union.

BHK call $x\in P$ and $y\in Q$ \emph{Ur-equivalent} if $P[x\to R]\sim Q[y\to S]$ for every $R\sim S$ \cite[Definition 4.8]{BHKfull}. Their Conjecture 4.11, also Conjecture 4.7 of the published extended abstract \cite{BHKshort}, asserts
\[
 x,y\text{ are Ur-equivalent}\quad\Longleftrightarrow\quad
 P\sim Q\ \text{ and }\ P-x\sim Q-y.                 \tag{1}
\]
The definition allows $P=Q$ and $R=S$ and imposes no connectivity restriction. One unequal evaluation with $R=S=E$ suffices to disprove the implication from the two polynomial premises to Ur-equivalence.

\begin{theorem}\label{thm:five}
Let $P$ have relations $a,b<c<d$ and isolated point $e$, with $x=a$. Let $Q$ be the disjoint union of $p<q<r$ and $s<t$, with $y=s$. Then $P\sim Q$ and $P-a\cong Q-s$, but
\[
 \Om_{P[a\to E]}(3)=138,\qquad \Om_{Q[s\to E]}(3)=140. \tag{2}
\]
Thus (1) fails already for a pair of five-point posets.
\end{theorem}
\begin{proof}
Fix the value $v$ at $c$. The values at $a,b$ have $v^2$ choices, the value at $d$ has $m+1-v$ choices, and $e$ has $m$ choices. Consequently
\[
 \Om_P(m)=m\sum_{v=1}^{m}v^2(m+1-v)
 =\frac{m^2(m+1)^2(m+2)}{12}
 =\binom{m+2}{3}\binom{m+1}{2}=\Om_Q(m).
\]
Both deletions are $C_3\sqcup C_1$. Cloning $a$ replaces the factor $v^2$ by $v^3$, whereas cloning $s$ replaces $C_2$ by two incomparable points below $t$. Hence
\[
 \Om_{P[a\to E]}(m)=m\sum_{v=1}^{m}v^3(m+1-v),\qquad
 \Om_{Q[s\to E]}(m)=\binom{m+2}{3}\sum_{v=1}^{m}v^2.
\]
At $m=3$ these are $3(3+16+27)=138$ and $10(1+4+9)=140$.
\end{proof}

\begin{corollary}\label{cor:six}
The criterion fails in a single six-point series-parallel poset, with both marks minimal.
\end{corollary}
\begin{proof}
Take $T=(0<3)\sqcup(\{1,2\}<4<5)$, with marks $0,1$. Its two deletions are the posets $P,Q$ of Theorem~\ref{thm:five}, so their order polynomials agree. Cloning $0$ gives count $14\cdot20=280$ at three, whereas cloning $1$ gives $6\cdot46=276$. Here $14=\sum_{v=1}^3v^2$, $20=\Om_P(3)/3$, $6=\Om_{C_2}(3)$ and $46=\sum_{v=1}^3v^3(4-v)$, by the same sums. The poset is built by ordinal sums and disjoint unions, hence is series-parallel. These deletions are not isomorphic: their component sizes are $1,4$ and $2,3$.
\end{proof}

\section{Isomorphic deletions in one path-shaped poset}
Points whose deletions are isomorphic and for which no ambient automorphism maps one to the other are called \emph{pseudo-similar} \cite[Definition 1.1]{Schroeder}. The next example gives a response failure under this stronger deletion condition.

\begin{theorem}\label{thm:eight}
Let $H$ be the transitive closure of the oriented cover path
\[
                  2<5>0<3<6>1<4<7.                 \tag{3}
\]
The minimal points $0$ and $1$ have isomorphic deletions and are pseudo-similar, but
\[
 \Om_{H[0\to E]}(3)=909,\qquad \Om_{H[1\to E]}(3)=911. \tag{4}
\]
\end{theorem}
\begin{proof}
Deleting a minimal point creates no new covers. The map $H-0\to H-1$ given by
\[
 1\mapsto0,\quad2\mapsto4,\quad3\mapsto2,\quad4\mapsto3,
 \quad5\mapsto7,\quad6\mapsto5,\quad7\mapsto6
\]
is bijective and carries the five covers of the first deletion onto the five covers of the second. It and its inverse preserve the full order, so $H-0\cong H-1$ and their order polynomials agree.

An automorphism preserves covers and thus induces an automorphism of the undirected path in (3). Only the identity and path reversal are possible. Reversal sends $2<5$ to $7<4$, contrary to $4<7$. Thus the poset has only the identity automorphism.

For the count, put $a=f(3)$, $d=f(6)$, $b=f(4)$ and $c=f(5)$. The only relation among these four values is $a\leq d$. The value at point $2$ has $c$ choices, and the value at point $7$ has $m+1-b$ choices. The admissible initial intervals at $0,1$ have lengths $\min(a,c),\min(b,d)$: the additional bounds from $0<6$ and $1<7$ are redundant since $a\leq d$ and $f(7)\geq b$. Define
\[
 U_k(a)=\sum_{c=1}^{m}c\min(a,c)^k,\qquad
 V_k(d)=\sum_{b=1}^{m}(m+1-b)\min(b,d)^k.
\]
The two distinct clones contribute the square of their interval length, with no symmetry divisor. Eliminating $b,c$ gives
\[
 \Om_{H[0\to E]}(m)=\sum_{d=1}^{m}V_1(d)\sum_{a=1}^{d}U_2(a),\qquad
 \Om_{H[1\to E]}(m)=\sum_{d=1}^{m}V_2(d)\sum_{a=1}^{d}U_1(a). \tag{5}
\]
At $m=3$ the vectors, indexed by $1,2,3$, are
\[
 U_1=(6,11,14),\quad U_2=(6,21,36),\quad
 V_1=(6,9,10),\quad V_2=(6,15,20).
\]
For example, $U_2(2)=1\cdot1^2+2\cdot2^2+3\cdot2^2=21$.
The products in (5) are $36+243+630=909$ and $36+255+620=911$.
\end{proof}

The underlying undirected path does have a reflection exchanging $0,1$. Thus this example is about orientation-sensitive poset pseudo-similarity; results on strictly pseudo-similar vertices of undirected trees do not apply merely because its cover graph is a tree.

\section{What the two polynomials forget}
For a weak map on $P-x$, let $t$ be the size of the interval of values admissible at $x$. BHK's $g_x^P(t,m)$ counts such maps with interval size $t$. Their substitution formula and full-response characterization are \cite[Propositions 4.4 and 4.9]{BHKfull}. Deletion, restoration and antichain cloning weight these maps by $1,t,t^2$, respectively. Thus the two premises in (1) fix the zeroth and first moments, while the counterexamples separate the second moment. This is BHK's existing framework, not a new response theorem.

For Theorem~\ref{thm:five}, at three the two distributions are $(9,12,9)$ and $(10,10,10)$: their difference $(-1,2,-1)$ has zero zeroth and first moments and second moment $-2$. For Theorem~\ref{thm:eight}, the distributions are $(179,115,30)$ and $(180,113,31)$, with the same difference. Formula (5) independently gives the needed count without relying on a histogram computation.

BHK's discussion following Conjecture 4.11 reports agreement for small posets without specifying a numerical cutoff. Theorem~\ref{thm:five} supplies a failure at five points under the stated definitions. We infer no claim about which cases the authors tested or intended.

\section{Scope, further extensions, and assurance}
\noindent\textbf{Scope and further directions.}
The results concern the three specified examples. No smallest-counterexample, uniqueness, exhaustive-census, general reconstruction or infinite-family theorem is claimed. A bounded primary-source search found no earlier refutation in the inspected material; this is not a priority or inactivity certificate. Broader pseudo-similarity censuses and fence-transfer programmes are separate questions, with current human-project overlap requiring reassessment before pursuit.

\noindent\textbf{Research standard, status and verification.}
Preparation follows \emph{AI-Assisted Mathematical Research Standard (AIM-R), version 2.6 Accepted} \cite{AIMR}. All principal results retain \emph{candidate} status. The displayed proofs are corroborated by exact integer assignment counts and finite controls. No human mathematician has examined the work in this workflow, and it has not been formally verified.

\noindent\textbf{AI assistance and actual human assessment.}
Robert Barritz directed the research and retains responsibility for release and corrections. OpenAI and Anthropic systems assisted with mathematical development, literature assessment, programming and exposition. Claude provided adversarial AI review of material used here. The accompanying assurance record documents contributions and review coverage.

\noindent\textbf{Tools and computational resources.}
Reproduction uses Python's standard library and exact integers, with topological assignments, brute-force map enumeration and analytic controls. The proofs require no program, solver, accelerator, network or external AI service.

\noindent\textbf{Reproducibility and supporting material.}
The accompanying \texttt{poset\_ur\_support\_v1\_1.zip} has entry guide \texttt{START\_HERE.md}, exact claim and review records, source and checking code, and the \emph{Verification and Reproducibility Report} at \texttt{verification/REPORT.md}. Its copy of this article matches the separate PDF.

\noindent\textbf{Reuse and declarations.}
The original article and accompanying original code and data are offered under CC0 1.0; cited third-party works retain their rights. This work received no specific external funding. The author declares no relevant financial or competing interests.

\noindent\textbf{Corrections.}
Reports should identify version 1.1 and the affected statement and may be submitted at \href{https://tally.so/r/XxVr7O}{\texttt{https://tally.so/r/XxVr7O}}. Released editions will be preserved and substantive corrections linked to affected versions under the AIM-R correction process.

\end{document}